\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\title{Endpoint obstruction and Sobolev regularity\\
for the Weil operator on a fixed interval}
\author{Kyle Cain}
\hypersetup{pdftitle={Endpoint obstruction and Sobolev regularity for the Weil operator on a fixed interval},pdfauthor={Kyle Cain}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study the self-adjoint operator associated with the Weil quadratic
form on a fixed interval of length $2\log\lambda$, $\lambda>1$.
Every eigenfunction belongs to $H^s$ for $0<s<1/2$. No nonzero eigenfunction, however, admits a finite partition
on which each restriction extends analytically across both endpoints
of its subinterval.
The obstruction is a logarithmic term at the right endpoint of the
last nonzero piece.

We apply these results to the approximation of the lowest even
eigenspace by reflected sums of dilates of prolate spheroidal wave
functions. For a fixed nonzero finite span of these profiles, the smallest
principal angle between its Fourier projection and the Ritz subspace
approximating the lowest even eigenspace has a strictly positive
limit as the Fourier cutoff tends to infinity. If the generating functions range over finite combinations of
even angular modes subject to vanishing at the origin, the resulting
profiles form a core for the even part of the quadratic form. With angular degree at most $2J$ and Fourier cutoff $N$,
the lowest Ritz value on the projected trial space exceeds the
lowest even eigenvalue by
$O_{\lambda,\varepsilon}(J^{-1+\varepsilon}+N^{-1+\varepsilon})$
for every $\varepsilon>0$.
\end{abstract}

\section{Introduction}
Connes and Consani \cite[Sec.~3]{cc} observed close numerical
agreement between low-lying eigenvectors of finite Fourier sections
of the Weil form and sums of dilates of prolate spheroidal wave
functions. Does this agreement become exact as the Fourier cutoff
increases? For the reflected sums studied here, the answer depends
on whether the space of prolate functions is also allowed to grow.

Fix $\lambda>1$ and put $q=\lambda^2$, $L=\log q$ and
$I=[-L/2,L/2]$. We work in $L^2(I,dt)$ and extend functions by zero
outside $I$ unless a periodic extension is specified. We study the
lowest eigenvalue in the even subspace without assuming that it is
simple or that it is the lowest eigenvalue on all of $L^2(I)$.

\paragraph{An obstruction at the endpoint (Theorem~\ref{thm:edge}).}
Suppose an eigenfunction is analytic on a finite partition and each
piece extends analytically across its endpoints. Write $h$ for the
last nonzero piece and $b$ for its right endpoint. The real-place term in the
eigenvalue equation contributes
\[
 -\tfrac12 h(x)\log(b-x),\qquad x\uparrow b.
\]
All other contributions have one-sided analytic extensions there,
including prime translations that move a jump to $b$. A zero of
$h$ of finite order merely postpones the singularity to a higher
derivative. This excludes every nonzero profile of the stated type,
regardless of parity or sign.

\paragraph{Fractional regularity (Lemma~\ref{lem:sobolev}).}
Every eigenfunction nevertheless lies in $H^s(I)$ for $0<s<1/2$.
The proof separates a periodic Fourier multiplier from a perturbation
bounded on each of these spaces. Inverting the eigenvalue equation
on sufficiently high frequencies then transfers the regularity of
the low modes to the full eigenfunction.

Theorem~\ref{thm:angle} gives the limiting angle for a fixed trial
space. Theorems~\ref{thm:dense} and~\ref{thm:core} treat an increasing
sequence of trial spaces. Theorem~\ref{thm:rate} gives quantitative
bounds for approximation in the form norm and for the Ritz values.

\subsection*{The trial functions}
Motivated by the approximate coefficient formula of Connes and
Consani \cite[eq.~(3.4)]{cc}, we associate to a function $\phi$ the
even profile
\begin{equation}\label{eq:profile}
 v_\phi(t)=e^{|t|/2}\sum_{1\le r\le\lambda e^{-|t|}}
             \phi(r e^{|t|}),\qquad t\in I.
\end{equation}
We call $\phi$ the seed of \eqref{eq:profile} and initially assume
that it is analytic in a neighborhood of $[1,\lambda]$. An example
is the linear combination of angular prolate spheroidal wave functions
$\phi=\psi_2\psi_0(0)-\psi_0\psi_2(0)$ of \cite[Sec.~3]{cc},
with angular degrees four and zero. Regularity through the right
endpoint also follows from the finite Fourier integral representation
of the nonzero prolate eigenfunctions. The finitely many cut points
$\pm\log(\lambda/r)$ give analytic pieces up to both ends.
A nonzero analytic seed gives a nonzero profile since only $r=1$
occurs near the right endpoint.

\paragraph{Two different constraints.}
The displayed two-mode seed vanishes at zero. Write $\chi_j$ for
the finite Fourier eigenvalue of $\psi_j$ on $[-\lambda,\lambda]$
for $j=0,2$ in the indexing of \cite{cc}. Evaluating at frequency
zero gives
\[
 \int_{-\lambda}^{\lambda}\phi(x)\,dx
 =(\chi_2-\chi_0)\psi_0(0)\psi_2(0).
\]
For the finite Fourier transform with kernel $e^{-2\pi ixy}$,
the eigenvalues of degrees $4k$ and $4k+2$ have positive and
negative sign, respectively, and distinct moduli
\cite[eqs.~(2.6)--(2.7)]{wzz}. Thus the two terms in $\phi$
cancel at the origin but their integrals do not cancel.
The combination in \cite[eq.~(21)]{acl} instead weights the two
coefficients by $\chi_0$ and $\chi_2$, respectively, to impose
zero integral. Our reflected sum uses only $[1,\lambda]$ and
requires no cancellation at frequency zero.

For clarity, if $\eta$ is an even cosine mode, the substitution
$u=e^t$ on the positive half gives exactly
\[
 \langle v_\phi,\eta\rangle
 =2\sum_{1\le r<\lambda}\int_1^{\lambda/r}
 u^{1/2}\phi(ru)\overline{\eta(\log u)}\,\frac{du}{u}.
\]
This explains the factor two in \cite[eq.~(3.4)]{cc}. The reflection is
part of our definition. We do not infer an exact inversion law for the
unreflected dilation sum.

A related distinction appears in \cite[Prop.~1.5]{hex}, which
discusses the two seed constraints and states that for $\lambda^2>2$
the unreflected images of a finite prolate span have trivial
intersection with each finite logarithmic Fourier space.
Such disjointness alone gives no positive limiting angle as the
Fourier spaces grow. Here we compare the reflected profiles with
a fixed continuum eigenspace and then with its Ritz approximations.
Our proofs do not use that proposition.

Throughout, $N$ tends to infinity with $q$ fixed.
The upper bound of Connes and Kastoris \cite[Thm.~1.1]{ck}
concerns energy at growing $\lambda$ using a corrected trial vector.
Our result neither applies automatically to that vector nor rules out
a vanishing angle in a growing-window limit.

\section{The logarithmic endpoint term}
Let $Q$ denote the unshifted Weil quadratic form on $I$. We impose
no moment conditions. We use angular frequency, with Fourier
transform $\widehat f(\xi)=\int_I f(t)e^{-i\xi t}\,dt$, and write
$\psi=\Gamma'/\Gamma$ for the digamma function.
Let $A$ be the self-adjoint operator of the closed lower bounded
Weil form of \cite[Prop.~2.1]{cc}. In the normalization of the
companion paper \cite{cain} its action in the interior consists of the kernel
$2\cosh((x-y)/2)$ on $I^2$, the translations
\[
 -\sum_{p^m<q}\frac{\log p}{p^{m/2}}
     \big(f(x+m\log p)+f(x-m\log p)\big),
\]
and the real-place term
\[
 -(\log\pi) f(x)+
 \int_0^\infty\left(\frac{e^{-2t}}t f(x)
 -K(t)[f(x+t)+f(x-t)]\right)dt,\qquad
 K(t)=\frac{e^{-t/2}}{1-e^{-2t}}.
\]
These formulas follow by polarization, with the integral cut off at
$t=\varepsilon$ before taking the limit. For a piecewise analytic
candidate it suffices to test on compact subintervals inside each
piece. There the cancellation at zero is uniform, and the far part
is absolutely integrable. Thus the displayed action is necessary
locally for any such eigenfunction.

Logarithmic boundary effects also occur for the Dirichlet logarithmic
Laplacian \cite{hls}. Here the shifted terms need separate attention
because they may carry an interior discontinuity to the endpoint.
The following argument requires no sign condition on the eigenfunction.

\begin{theorem}[Logarithmic endpoint obstruction]\label{thm:edge}
No nonzero eigenfunction of $A$ is piecewise analytic on a finite
partition of $I$, with each piece extending analytically across
its own closed interval.
\end{theorem}
\begin{proof}
Let $b$ be the right endpoint of the last nonzero piece. Choose $a<b$
inside that piece and write $h$ for its analytic extension.
For $a<x<b$ split the integral at the two distances to $a,b$,
using $[a,b]$ for the local part. More explicitly, distribute half
the diagonal counterterm to each side and write
$K(t)=1/(2t)+k(t)$ with $k$ analytic at zero. On a side of length
$d$ the constant part contributes
\[
 h(x)\lim_{\varepsilon\downarrow0}
 \left(\int_\varepsilon^\infty\frac{e^{-2t}}{2t}\,dt
             -\int_\varepsilon^d\frac{dt}{2t}\right)
 =h(x)(C-\tfrac12\log d).
\]
The remaining local integrals have integrands
$-(h(x\pm t)-h(x))/(2t)-k(t)h(x\pm t)$,
analytic across $t=0$. Their limits $d=b-x,x-a$ vary analytically.
The integral over $y<a$ has an analytic kernel near $x=b$ by
separation, and $f$ vanishes to the right of $b$. The pole kernel
is analytic. Every translated piece has a one-sided analytic germ
as $x\uparrow b$, even if a translated cut lands exactly at $b$.
Consequently for some analytic $H$ near $b$,
\[
 (A-\mu)f(x)=-\tfrac12 h(x)\log(b-x)+H(x),\qquad x\uparrow b.
\]
If $h$ has a zero of order $j\ge0$ at $b$ (order zero for a nonzero
value), the $j$th derivative of the first term is unbounded.
Equality to zero almost everywhere would imply equality throughout
the open one-sided neighborhood by continuity, a contradiction.
\end{proof}

\section{The limiting angle for a fixed trial space}
Reflection commutes with $A$. The restriction of $A$ to the even subspace
has compact resolvent. Indeed, by Stirling's formula the real-place
multiplier $\Re\psi(1/4+i\xi/2)-\log\pi$ is
$\log(2+|\xi|)+O(1)$. The other terms are bounded for fixed $q$.
Thus a bounded set in the form norm has uniformly small Fourier
tails. The Fourier transform restricted to any bounded frequency
interval is Hilbert--Schmidt on $L^2(I)$, which proves compactness
of the form domain embedding. By reflection and
\cite[Lemma~2.2]{cc}, the cosine polynomials form a core for the
restriction of $Q$ to the even subspace.

Let $e$ be the lowest even eigenvalue, $P$ its spectral projection,
$r_0=\operatorname{rank}P$, and $\Delta$ the gap from $e$ to the next
distinct even eigenvalue. Let $F_N$ be the orthogonal projection onto
\[
 \mathcal F_N=\operatorname{span}\{\cos(2\pi jt/L):0\le j\le N\}.
\]
Denote the eigenvalues of the restriction of $Q$ to $\mathcal F_N$
by $e_{1,N}\le\cdots\le e_{N+1,N}$, counted with multiplicity.
When $e_{r_0,N}<e_{r_0+1,N}$, let $P_N$ be the orthogonal projection
onto the span of the first $r_0$ Ritz vectors.

For any nonzero finite-dimensional space $V$ of even piecewise
analytic functions (with analytic extensions through the closed
pieces as in Theorem~\ref{thm:edge}) let $R,R_N$ project onto $V,F_NV$ respectively.

\begin{theorem}[Separation of a fixed trial space]\label{thm:angle}
For all sufficiently large $N$, $P_N$ is defined and $F_N$ is
injective on $V$. Put
\[
 s_N=\inf_{\substack{v\in F_NV\\\|v\|=1}}\|(1-P_N)v\|,
 \qquad s=\inf_{\substack{v\in V\\\|v\|=1}}\|(1-P)v\|.
\]
Then $s>0$ and $s_N\to s$. More precisely,
\[
 |s_N-s|\le
 \sqrt{(e_{r_0,N}-e)/\Delta}+\|(1-F_N)R\|,
 \qquad \|(1-F_N)R\|=O_V(N^{-1/2}).
\]
\end{theorem}
\begin{proof}
Here $s_N$ and $s$ are the sines of the smallest principal angles. Theorem~\ref{thm:edge} implies $V\cap\operatorname{ran}P=0$, hence strict
positivity by compactness of the unit sphere of $V$.
The min--max principle and the form core give $e_{r_0,N}\downarrow e$ and eventual
separation of the cluster. On $\operatorname{ran}P_N$ the spectral
gap bounds $\Delta\|(1-P)v\|^2$ by $(e_{r_0,N}-e)\|v\|^2$.
For equal finite ranks the norm of the difference of projections
equals the largest sine of the principal angles, by the singular value
decomposition of the matrix of inner products between orthonormal
bases of the two subspaces. Thus the square root bounds
$\|P_N-P\|$. Likewise $F_N$ is eventually injective on $V$ by
operator norm convergence on the finite-dimensional space $V$, and $\|R_N-R\|=\|(1-F_N)R\|$ since
$F_Nv$ is the closest point in $F_NV$ to $v\in V$.
Replacing either projection separately changes the minimum sine
by at most its norm change, using symmetry of the smallest angle
($\|PR\|=\|RP\|$). Finally integration by parts on each piece gives
$O_V(j^{-1})$ Fourier coefficients uniformly on the unit sphere by
finite dimensionality. Summing their squared tails proves the rate.
\end{proof}

\paragraph{A dual bound for the distance to the eigenspace.}
For unit $v\in V$, any even $w\in\operatorname{Dom}(A)$ with
$(A-e)w\ne0$ gives
\[
 \frac{|\langle v,(A-e)w\rangle|}{\|(A-e)w\|}
 \le \|(1-P)v\|
 \le \sqrt{(Q(v)-e)/\Delta}.
\]
The first inequality is Cauchy--Schwarz on the orthogonal complement,
the second the spectral theorem. Piecewise analytic functions have
finite form energy by their Fourier decay. The supremum on the left
is exact since the range is the orthogonal complement by the gap.
For a family of dimension greater than one, a single test $w$
cannot give a positive lower bound uniformly over its unit sphere:
the numerator vanishes on the kernel of one linear functional.
The upper bound needs continuum information. The spacing between finite Ritz values need not be a lower bound for $\Delta$.

\section{Approximation by increasing prolate spaces}
Let $\mathcal P_J$ be the span of the even angular prolate spheroidal
wave functions of degrees $0,2,\ldots,2J$ with parameter $2\pi q$,
rescaled from $[-1,1]$ to $[-\lambda,\lambda]$. Define
\[
 V_J=\{v_\phi:\phi\in\mathcal P_J,\ \phi(0)=0\},
\]
where $v_\phi$ is given by \eqref{eq:profile}. We now allow both
signs of the finite Fourier eigenvalues.

\begin{theorem}[$L^2$ approximation]\label{thm:dense}
The union of the spaces $V_J$ is dense in the even subspace of
$L^2(I)$. The smallest principal angle between $F_NV_J$ and
$\operatorname{ran}P_N$ tends to zero as $J,N\to\infty$ independently.
\end{theorem}
\begin{proof}
On $L^2([1,\lambda],du)$ put
$T_r h(u)=\mathbf1_{ru\le\lambda}h(ru)$ for positive integers $r$,
using zero extension. Then $\|T_r\|\le r^{-1/2}$ and $T_rT_s=T_{rs}$.
The operators vanish for $r>\lambda$. Hence
\[
 B=\sum_{r\le\lambda}T_r,\qquad
 B^{-1}=\sum_{r\le\lambda}\mu(r)T_r
\]
by the divisor identity for the M\"obius function $\mu$.
The map $Uh(t)=e^{|t|/2}h(e^{|t|})$
is onto the even space and multiplies norms by $\sqrt2$.
Thus seed errors on $[1,\lambda]$ amplify by at most
$\sqrt2\sum_{r\le\lambda}r^{-1/2}$ under $UB$.

To check density of the restricted seeds, rescale to $y=u/\lambda$.
Approximate any target on $[1/\lambda,1]$ by a smooth function
supported in its interior, extended evenly by zero to $[-1,1]$.
Call this extension $H$. The regular angular operator
\[
 D=-\partial_y((1-y^2)\partial_y)+(2\pi q)^2y^2
\]
has the even angular modes as an orthonormal eigenbasis after
normalization. Indeed its regular realization is the Legendre
operator (diagonal in normalized Legendre polynomials) plus a
bounded even potential, hence has compact resolvent. The finite
even spectral sums $H_j$ converge to $H$ in form norm since $H$
is smooth with compact interior support. This norm, augmented by
the $L^2$ norm, controls $H^1([-1/2,1/2])$, so $H_j(0)\to0$.
Subtract $H_j(0)$ times the lowest mode normalized to value one at
zero. That value is nonzero before normalization by evenness and
ODE uniqueness. The corrected sums still converge in $L^2$.
In fact for fixed $H$ the error decays faster than every inverse
power of $j$, since $H$ lies in the domain of every power of $D$ and the eigenvalues
grow quadratically by bounded perturbation. This rate need not
survive the initial smooth approximation.

Finally choose a unit vector $g\in\operatorname{ran}P$ and a fixed profile $v$
within $\varepsilon<1/2$ of $g$. For every sufficiently large family
it belongs to $V_J$. Then
$\|F_Nv-g\|\le\varepsilon+\|(1-F_N)g\|$.
Normalization at most doubles this error. Since $P_N\to P$ in norm,
the asserted joint limit follows by letting $\varepsilon$ decrease.
\end{proof}
\begin{theorem}[Approximation in the form norm]\label{thm:core}
The union of the enlarged spaces $V_J$ is a form core in the even
sector. The minimum Rayleigh quotients on $V_J$ tend to $e$.
The same holds on $F_NV_J$ along every joint limit $J,N\to\infty$.
The distance in the form norm from any unit minimizer to $\operatorname{ran}P$ tends to zero.
\end{theorem}
\begin{proof}
For zero-extended functions on $I$, convergence in $L^2$ with
uniformly bounded total variation implies convergence in form norm.
Indeed the Fourier transforms of the differences are uniformly
$O(1/|\xi|)$ by integration by parts, and
$\log(2+|\xi|)/\xi^2$ is integrable at infinity.

Take an even cosine polynomial $g$. On $[1,\lambda]$ its inverse seed
$B^{-1}U^{-1}g$ is piecewise smooth with finitely many jumps.
Approximate this seed by smooth interior functions with uniformly
bounded variation and supremum norm. For instance trim both ends by
$\varepsilon$, extend by zero and convolve with a positive smooth
mollifier of radius $\varepsilon/2$ and mass one. Trimming costs at
most two endpoint jumps of bounded size, and convolution does not
increase variation. The map $UB$ preserves these uniform bounds up
to a window-dependent constant by monotone substitution, finitely
many cuts, multiplication by a smooth weight on each half, and
reflection. Thus the resulting profiles converge to $g$ in form norm.

For each fixed smooth seed use the corrected spectral sums above.
Their errors tend to zero even in the ordinary $H^1([-1,1])$ norm.
Indeed for normalized Legendre polynomials $p_k$,
$\|p_k'\|_2^2=(2k+1)k(k+1)/2$ by the Legendre derivative recurrence.
Cauchy--Schwarz in the Legendre expansion therefore bounds the
$H^1$ norm by a constant times the graph norm of the square of the Legendre operator, using the summable majorant $O(k^3/(1+k^8))$.
To see convergence in this stronger norm, write the Legendre operator
as $D_0=D-W$ with $W=(2\pi q)^2y^2$. Multiplication by $W$ is bounded
in the $D_0$ graph norm since its Legendre matrix is bounded and
banded with bandwidth two. The $D$ and $D_0$ graph norms are
equivalent by bounded perturbation. If $f\in\operatorname{Dom}(D^2)$,
then $Df$ and $Wf$ both belong to $\operatorname{Dom}(D_0)$, so
$D_0f=Df-Wf$ belongs to that domain as well. Applying $D_0$ gives
\[
 \|D_0^2 f\|\le \|D^2 f\|+\|WDf\|+\|D_0Wf\|
 \le C(\|D^2 f\|+\|f\|),
\]
where $\|Df\|^2\le\|D^2f\|\|f\|$. The spectral tails converge in this
norm, as does the correction at zero. Ordinary $H^1$ convergence
controls both variation and supremum norm. Applying the preceding
argument to the profiles and then using the cosine core proves
the first assertion.

For each fixed profile $v$, also $F_Nv\to v$ in form norm.
Here a separate argument is needed because partial sums need not
have uniformly bounded variation. Their periodic Fourier coefficients
are $O_v(1/(1+|j|))$. For the
zero-extended sums the Fourier transform is bounded uniformly by
\[
 C_L C_v\sum_{j\in\mathbb Z}
 \frac{1}{(1+|j|)(1+|L\xi/(2\pi)-j|)}
 \ll_{L,v}\frac{\log(2+|\xi|)}{1+|\xi|}.
\]
This follows by integrating each exponential, then splitting the sum
near zero, near $L\xi/(2\pi)$ and outside twice its magnitude.
Dominated convergence gives the claim. A fixed near-minimizer from
the core thus supplies a trial vector for every sufficiently large
pair $J,N$. The variational lower bound is $e$. Finally for unit
minimizers $u$, $Q(u)-e\to0$ controls $\|(1-P)u\|^2$ by the gap
and equals $(Q-e\|\cdot\|^2)((1-P)u)$.
\end{proof}
One may therefore choose coefficients by minimizing the compressed
Weil form on the enlarged span, after removing linear dependencies.
The next section gives rates for both approximation procedures. These bounds do not establish a faster rate for the prolate spaces.

\section{Quantitative convergence at fixed window}
Groskin \cite[Sec.~8.1]{groskin} reports empirical Galerkin exponents
and distinguishes them from Sobolev regularity theorems. We derive
an upper bound from the eigenvalue equation at fixed window.
It need not give the sharp rate observed over any finite range of
cutoffs. Let $\|\cdot\|_+$ denote
the shifted form norm in the even sector, defined by
$\|f\|_+^2=Q(f)+(1-e)\|f\|^2$.
All implicit constants below may depend on the window and the exponents.

\begin{theorem}[Rates of approximation]\label{thm:rate}
For each $0<\alpha<1/2$ and every unit vector $g\in\operatorname{ran}P$,
\[
 \inf_{v\in F_NV_J}\|v-g\|_+
 \ll_{\lambda,\alpha} J^{-\alpha}+N^{-\alpha}.
\]
For the minimum Rayleigh quotient $e_{J,N}$ on that space,
\[
 0\le e_{J,N}-e\ll_{\lambda,\alpha}J^{-2\alpha}+N^{-2\alpha}.
\]
The same bounds apply to $V_J$ alone or the full even Fourier
section alone, dropping the unused term. For any unit minimizer
$u$ the distance $\|(1-P)u\|_+$ is at most
$\sqrt{(1+\Delta^{-1})(e_{J,N}-e)}$.
\end{theorem}

\subsection*{Regularity of the restricted operator}
\begin{lemma}[Fixed-window Sobolev regularity]\label{lem:sobolev}
On $L^2(I)$, $A=M+C$ on $\operatorname{Dom}(M)$, where $M$ is the periodic Fourier multiplier defined below
and $C$ is bounded both on $L^2$ and on $H^s(I)$ for $0<s<1/2$.
In particular, every eigenfunction of $A$ belongs to $H^s(I)$ for every $0<s<1/2$.
\end{lemma}
\begin{proof}
We give the details since control of the logarithmic form norm
alone would not give a power rate. Fix $0<s<1/2$.
We use the usual $H^s$ norm, equivalently the $L^2$ norm together
with the difference seminorm of kernel $|x-y|^{-1-2s}$.
On a fixed interval zero extension is bounded in this norm, and
the periodic and interval norms are equivalent. To see this,
the additional squared seminorms are bounded by a constant times
the integral of $|f|^2$ weighted by distance to the ends to power
$-2s$. At the left end, rescale to $(0,1)$ and average
$|f(x)|^2\le2|f(x)-f(y)|^2+2|f(y)|^2$ over $Rx<y<2Rx$
for $x<1/(2R)$. After multiplication by $x^{-2s}$ and integration,
the first term is bounded by a constant depending on $R,s$ times
the squared seminorm. Changing variables $y=tx$ bounds the second
by $2R^{2s-1}$ times the full weighted integral. Take $R$ large
and absorb, first for smooth functions and then by density.
The remaining interval has bounded weight. Reflection gives the
other end. For the reverse inequality the circular distance is bounded above by the interval distance.
The periodic Fourier norm follows also by integrating
squared translation differences and using Parseval.

Let $M$ be the periodic multiplier with entries
\[
 m_j=\Re\psi(1/4+i\pi j/L)-\log\pi,\qquad j\in\mathbb Z.
\]
We claim $A=M+C$ where $C$ is bounded on both $L^2$ and periodic
$H^s$. The pole kernel is smooth and the prime terms are finitely
many restricted translations, bounded by zero extension.
For the real term, use the same integral as above with periodic
instead of zero extension. Evaluation on exponentials gives $M$
by the digamma integral. Subtraction leaves the integral kernel
\[
 \sum_{k\ne0}K(|x-y+kL|).
\]
Indeed one can first cut off the singularity and then pass to
the limit on trigonometric polynomials by integrability at the
two corners. Terms with $|k|\ge2$ sum smoothly. At either corner
the only singular part, in distances $x,y$ from opposite ends,
is $1/(2(x+y))$. For $f$ extended by zero from $(0,L)$,
\[
 \int_0^L\frac{f(y)}{x+y}\,dy
 =\int_0^\infty\frac{f(tx)}{1+t}\,dt,\qquad x>0 .
\]
On the line dilation scales the $L^2$ norm by $t^{-1/2}$ and the
homogeneous seminorm by $t^{s-1/2}$. Both factors are integrable
against $dt/(1+t)$. Minkowski, restriction and the norm equivalence
prove the claim. Here the operator on the positive half-line is
estimated by restricting the integral of $f(tx)$ defined on the whole
line. The reflected corner has the same bound. The resulting bounded
operator $C$ is symmetric by the paired translates and the symmetric
kernels. Trigonometric polynomials are a core for $M$ by truncation.
The comparison is an identity of forms on this core. Indeed,
pairing with another polynomial bounds the corner integrands by
a constant times $(x+y)^{-1}$ in corner coordinates, an integrable
majorant independent of the cutoff. The common form core extends the identity from
polynomials to the closed forms, hence to the operators on
$\operatorname{Dom}M$ by bounded perturbation.

Suppose $Ag=ag$. Let $\Pi_K$ be the Fourier projection onto all
frequencies $|j|\le K$, of both parities. Since $m_j\to+\infty$,
for sufficiently large $K$ we may define $D_K$ to be the multiplier
$(m_j-a)^{-1}$ on $|j|>K$ and zero elsewhere. Applying $D_K$ to
$(M-a)g=-Cg$ gives
\[
 (1+D_K C)g=\Pi_Kg.
\]
The norm of $D_K$ tends to zero on both $L^2$ and periodic $H^s$.
Choose $K$ so that $\|D_K C\|<1$ on both spaces.
The two Neumann series applied to $\Pi_Kg$ agree in
$L^2$, by the continuous inclusion of periodic $H^s$ in $L^2$. This proves the regularity assertion without presupposing
that $g$ lies in the stronger space.
\end{proof}
\paragraph{What the regularity estimate leaves open.}
Andrews, Connes and La Gatta \cite[Sec.~6, p.~28, eq.~(46)]{acl}
discuss the logarithmic Sobolev control supplied by the eigenvalue
equation. Lemma~\ref{lem:sobolev} gives stronger Sobolev regularity
at each fixed $\lambda$. Their normalization at $u=1$ requires
control at $t=\log u=0$, the \emph{center} of $I$. The estimates
above give neither a modulus of continuity there nor bounds uniform
in $\lambda$.

The restriction $s<1/2$ enters the proof at the cuts. At $s=1/2$
the homogeneous dilation integral diverges. Cutting a constant to
half a period gives Fourier coefficients proportional in modulus to
$|\sin(\pi j/2)|/|j|$ for $j\ne0$, hence an infinite $H^{1/2}$
seminorm. This shows a limitation of the cut estimate. Whether the
eigenfunctions themselves enjoy further regularity is a separate
question.

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
Choose $\alpha<s<1/2$. The periodic representation implies
$\|(1-F_N)g\|_+\ll N^{-\alpha}\|g\|_{H^s}$ on even functions,
by $\log(2+n)\ll (1+n)^{2(s-\alpha)}$. It also implies
$\|F_N h\|_+\ll\|h\|_+$ uniformly in $N$, since adding a sufficiently
large constant to $M$ gives an equivalent diagonal form norm.

For the angular approximation, take the inverse seed $B^{-1}U^{-1}g$,
rescale it to $[1/\lambda,1]$, extend by zero and reflect evenly
to obtain $H$ on the line. This map is bounded in $H^s$ by the
extension estimate, finite dilations, and smooth bi-Lipschitz
changes of variable on compact intervals. Conversely the map back
from an even seed to its profile is bounded in $H^t$ for
$0\le t<1/2$ by the same argument. Its norm into the form space
is bounded for every such $t>0$ by the logarithmic multiplier.

Take $0<t<s$ and $0<b<1$ with $b(s-t)>\alpha$.
Mollify $H$ at scale $h=J^{-b}$ with a smooth even compactly
supported mass-one kernel, obtaining $H_h$. It vanishes near zero
for large $J$. Fourier transformation gives
\[
 \|H-H_h\|_{H^t(\R)}\ll h^{s-t}\|H\|_{H^s(\R)},\qquad
 \|(1+D)^m H_h\|_{L^2(-1,1)}\ll_m h^{-2m}\|H\|_2 .
\]
For the second bound use the differential expression on the
restriction of the smooth convolution. Smooth functions up to the
ends belong to the domain of every power of $D$ by repeated application
of the differential expression with vanishing endpoint flux.
For the angular projection $S_J$ through degree $2J$, the graph
estimate in the preceding section and spectral expansion yield
\[
 \|(1-S_J)H_h\|_{H^1(-1,1)}
 \ll_m J^{4-2m}h^{-2m}\|H\|_2,\qquad m>2.
\]
Choose an integer $m$ with $2m(1-b)>4+\alpha$. Point evaluation
on $H^1$ is bounded, so subtracting the value at zero times the
fixed normalized lowest mode costs the same order. Mapping back
gives a profile $v_J$ with $\|v_J-g\|_+\ll J^{-\alpha}$.
The estimates are uniform on the unit sphere of $\operatorname{ran}P$ by finite dimensionality. Applying $F_N$ and the triangle inequality proves
the joint assertion.

Finally for $v$ close to $g$, $\|v\|\ge1/2$ and
\[
 Q(v)-e\|v\|^2=Q(v-g)-e\|v-g\|^2\le\|v-g\|_+^2 .
\]
Division and minimization give the squared rate. The final estimate
follows from the spectral gap on the orthogonal complement.
\end{proof}

\paragraph{Imposing both seed constraints.}
At fixed $\lambda$ the same estimates hold if one additionally
requires zero integral on the full seed interval. Indeed choose a
smooth even bump $\eta$ of integral one supported in
$0<|y|<1/\lambda$ in rescaled coordinates. Replace $H_h$ before
angular projection by
$H_h-\eta\int_{-1}^1 H_h$. This leaves its restriction to
$[1/\lambda,1]$ unchanged, preserves vanishing at zero and obeys
the same power-domain bound by Cauchy--Schwarz. Only the restriction
is used for the mollification error. To restore both conditions after
projection, let $Cw=(w(0),\int_{-1}^1w)$. The images under $C$ of
the constant function and $\eta$ are independent. Their angular
projections converge in $H^1$ by the graph estimate, hence for some
fixed $J_0$ their projected images remain independent. This gives a
bounded right inverse $R_C$ into the first $J_0+1$ even modes.
For $J\ge J_0$ subtract $R_C C$ applied to the projected seed.
Its norm in $H^1$ is bounded by a constant times the projection
error since the unprojected modified seed lies in $\ker C$.
The same rate follows. The argument uses both signs of the finite Fourier eigenvalues.

\paragraph{Consequence for the fixed family.}
The same Fourier estimate uniformly on the unit sphere of $\operatorname{ran}P$
gives $e_{r_0,N}-e\ll N^{-2\alpha}$ by min--max on its projected
image, eventually of dimension $r_0$. Consequently Theorem~\ref{thm:angle} gives $|s_N-s|\ll_{\lambda,V,\alpha} N^{-\alpha}$.
The limiting angle is strictly positive by Theorem~\ref{thm:angle}.
The estimates for increasing families use both congruence classes of even degrees.
The high-mode inverse requires a cutoff at which
$\inf_{|j|>K}|m_j-a|$ exceeds both norms of $C$. Even at fixed
exponent this choice can grow exponentially in a bound for those
norms. Consequently the argument alone gives no effective
comparison at the exponentially small prolate scale.
We make no uniform claim in $\lambda$, and the implicit
constants give no certified stopping criterion.
\section{Numerical illustrations}
\paragraph{Distance between two lines.}
For $q=5$, let $u_N$ be a real unit Ritz vector for $e_{1,N}$
and $v_N$ the normalized cosine projection of the trial profile in
each column. We report $\min_\pm\|u_N\pm v_N\|=2\sin(\theta/2)$,
where $\theta$ is the angle between the two lines. If $r_0>1$,
this comparison with a single Ritz vector does not measure the
angle to $\operatorname{ran}P_N$.
\begin{center}
\begin{tabular}{rrr}
\toprule
$N$ & $r=1$ only & $r=1,2$\\
\midrule
4&0.06723147&0.06723762\\
8&0.01071384&0.01071997\\
16&0.00085195&0.00084557\\
32&0.00071339&0.00070693\\
64&0.00058360&0.00057705\\
128&0.00040856&0.00040184\\
256&0.00036160&0.00035480\\
\bottomrule
\end{tabular}
\end{center}
Both columns use the angular degree-four and degree-zero seed of
Section 1. In the first column only its first dilation is retained.
For reproduction use the even matrix of \cite{cain} with the cosine
basis shifted to the left endpoint. Its $j$th cosine differs from
the centered one by $(-1)^j$; apply the same convention to the trial
coefficients. We normalized the starting vector
$x_j=1+(j\bmod 7)/10$ for $0\le j\le N$ and applied ten steps of
inverse iteration, normalizing after each solve. The solves used
373-bit working precision. We converted the resulting coefficients
to double precision for the distance calculation. The angular
eigensolve and quadrature below also used double precision.

Put $B=\max(96,2N+32)$ for this table. In normalized Legendre coordinates
let $X_{k-1,k}=X_{k,k-1}=k/\sqrt{4k^2-1}$ for $1\le k\le B$, with
other entries zero. Restrict $\operatorname{diag}(k(k+1))+(10\pi)^2X^2$
to even indices $0\le k<B$ after squaring. Use the first and third
eigenvectors for the two angular modes, evaluated at $u/\lambda$.
Integrate each term separately by $B$-point Gauss--Legendre quadrature
in $t$ on $[0,\log(\lambda/r)]$, doubling by reflection. These are numerical estimates without interval
certification. The table does not determine the limiting distance,
the continuum multiplicity or the sharp exponent of the Ritz error.
No positivity assumption about the global Weil form is used.

\paragraph{Angular family comparison.}
At $q=5,N=16$ the lowest Ritz value on $\mathcal F_N$ is approximately
$1.767\times10^{-17}$. Entries are minimum Rayleigh quotients
in units of $10^{-17}$. We subtract a multiple of the degree-zero mode from
each higher mode to enforce vanishing at zero.
\begin{center}
\begin{tabular}{rrr}
\toprule
Maximum degree & Degrees $4k$ & All even degrees\\
\midrule
4 & 2.649 & 2.645\\
8 & 2.255 & 2.243\\
12 & 2.223 & 2.204\\
16 & 2.217 & 2.191\\
\bottomrule
\end{tabular}
\end{center}
Here $B=96$. For a matrix $Y$ of projected trial columns
we use the smallest generalized eigenvalue of
$(Y^*A_NY,Y^*Y)$, where $A_N$ is the even Fourier matrix.
The family using all even degrees has twice as many trial vectors. We use double
precision for the angular basis and quadrature before high-precision
compression. At each maximum degree the larger space contains the smaller one.
The min--max principle therefore gives the observed ordering. The table does not establish a faster asymptotic rate. We leave
convergence for degrees $4k$ alone open.
\paragraph{Disclosure.} OpenAI tools assisted with the arguments,
numerical experiments and manuscript preparation.

\end{document}